\documentclass[12pt,a4paper]{article}
\pdftrailerid{}
\usepackage[paper=a4paper,twoside=false,left=24mm,right=24.12mm,top=24mm,bottom=24mm,headheight=16pt,headsep=13pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm,booktabs,graphicx,array,tabularx,enumitem}
\usepackage[T1]{fontenc}
\usepackage[variablett,nomath]{lmodern}
\usepackage{xcolor,tikz}
\input{glyphtounicode}
\pdfglyphtounicode{Delta}{0394}
\pdfglyphtounicode{mu}{03BC}
\pdfglyphtounicode{epsilon1}{03F5}
\pdfglyphtounicode{epsilon}{03B5}
\pdfglyphtounicode{lscript}{2113}
\pdfglyphtounicode{equivasymptotic}{224D}
\pdfglyphtounicode{lessmuch}{226A}
\pdfglyphtounicode{negationslash}{0338}
\pdfglyphtounicode{mapsto}{21A6}
\pdfglyphtounicode{floorleft}{230A}
\pdfglyphtounicode{floorright}{230B}
\pdfglyphtounicode{bardbl}{2225}
\pdfglyphtounicode{unionsq}{2294}
\pdfglyphtounicode{arrowhookleft}{21AA}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{radical}{221A}
\pdfglyphtounicode{summation}{2211}
\pdfglyphtounicode{integral}{222B}
\pdfglyphtounicode{product}{220F}
\pdfglyphtounicode{parenleft}{0028}
\pdfglyphtounicode{parenright}{0029}
\pdfglyphtounicode{braceleft}{007B}
\pdfglyphtounicode{braceright}{007D}
\pdfglyphtounicode{bracketleft}{005B}
\pdfglyphtounicode{bracketright}{005D}
\pdfglyphtounicode{union}{222A}
\pdfglyphtounicode{intersection}{2229}
\pdfglyphtounicode{coproduct}{2210}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{unionsqtext}{2294}
\pdfglyphtounicode{unionsqdisplay}{2294}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{radicalBigg}{221A}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{uniontext}{222A}
\pdfglyphtounicode{uniondisplay}{222A}
\pdfglyphtounicode{intersectiontext}{2229}
\pdfglyphtounicode{intersectiondisplay}{2229}
\pdfglyphtounicode{coproducttext}{2210}
\pdfglyphtounicode{coproductdisplay}{2210}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{titlesec,fancyhdr,caption}
\usepackage[unicode,colorlinks=true]{hyperref}
\usepackage{bookmark,lastpage}
\definecolor{ink}{HTML}{152F43}
\definecolor{muted}{HTML}{465E70}
\definecolor{teal}{HTML}{006862}
\definecolor{ochre}{HTML}{A3441D}
\definecolor{sea}{HTML}{92D2C7}
\definecolor{clay}{HTML}{F7BC8F}
\definecolor{fog}{HTML}{E7EFF3}
\definecolor{grid}{HTML}{899EAC}
\hypersetup{linkcolor=teal,urlcolor=teal,citecolor=teal,pdfauthor={Fedor B. Lyudogovskiy}}
\fancypagestyle{first}{\fancyhead{}}
\titleformat{\section}{\sffamily\bfseries\LARGE\color{ink}\raggedright}{\textcolor{teal}{\thesection}}{.65em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{teal}\raggedright}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{11pt plus 3pt minus 1pt}{8pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 2pt}{5pt}
\newtheoremstyle{our}{7pt}{6pt}{\normalfont}{}{\sffamily\bfseries\color{ink}}{.}{.6em}{}
\theoremstyle{our}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\setlist{nosep,leftmargin=6mm,itemsep=3pt}

\newcommand{\START}{\setlength{\abovedisplayskip}{5pt plus 1.5pt minus 1pt}\setlength{\belowdisplayskip}{5pt plus 1.5pt minus 1pt}\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}}
\newcommand{\lead}[1]{\par\noindent{\sffamily\bfseries\color{ink}#1.}\enspace}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}
\newcommand{\vv}{\varnothing}\newcommand{\M}{\mathcal M}\newcommand{\D}{\mathcal D}
\newcommand{\St}{\mathcal L}\newcommand{\CalC}{\mathcal C}
\newcommand{\R}{\mathbb R}
\newcommand{\dx}{\,\mathrm{d}}
\newcommand{\one}{\mathbf 1}

\newcommand{\oeis}[1]{\href{https://oeis.org/A#1}{A#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\,\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\,#1}}
\newcommand{\nextpage}{\clearpage}

\AtBeginDocument{\lefthyphenmin=2\righthyphenmin=3\relax}
\newcommand{\pdfrelation}[2]{\mathrel{\pdfliteral direct{/Span << /ActualText <FEFF#1> >> BDC}#2\pdfliteral direct{EMC}}}
\NewCommandCopy{\originalmapsto}{\mapsto}
\NewCommandCopy{\originalhook}{\hookrightarrow}
\NewCommandCopy{\originallong}{\longrightarrow}
\NewCommandCopy{\originalLong}{\Longrightarrow}
\NewCommandCopy{\originalnotin}{\notin}
\renewcommand{\mapsto}{\pdfrelation{21A6}{\originalmapsto}}
\renewcommand{\hookrightarrow}{\pdfrelation{21AA}{\originalhook}}
\renewcommand{\longrightarrow}{\pdfrelation{27F6}{\originallong}}
\renewcommand{\Longrightarrow}{\pdfrelation{27F9}{\originalLong}}
\renewcommand{\notin}{\pdfrelation{2209}{\originalnotin}}
\renewcommand{\ne}{\pdfrelation{2260}{\not=}}
\newcommand{\notequiv}{\pdfrelation{2262}{\not\equiv}}
\NewCommandCopy{\originalboth}{\longleftrightarrow}
\renewcommand{\longleftrightarrow}{\pdfrelation{27F7}{\originalboth}}

\hypersetup{pdflang={en-GB},pdfkeywords={partition graph, coloured partitions, Ferrers diagrams, degree maximisers, Jacobi triple product, local limit theorem, connected components}}
\newcommand{\headertext}{Coloured partitions near a staircase}
\hypersetup{pdftitle={Coloured Partitions and Degree Maximizers near a Staircase},pdfsubject={Combinatorics of integer partitions and local limits}}
\begin{document}
\START
{\linespread{1.035}\selectfont\setlength{\parskip}{3pt}\START
\thispagestyle{first}
\begin{center}
{\sffamily\bfseries\fontsize{21.5}{26}\selectfont\color{ink}
Coloured Partitions and Degree Maximizers\\[2pt]near a Staircase\par}
\vspace{8pt}
{\large Fedor B. Lyudogovskiy}\\[3pt]
{\small\sffamily\href{https://orcid.org/0000-0001-6405-8744}{ORCID 0000-0001-6405-8744}}
\end{center}
\vspace{4pt}
\noindent\textbf{Abstract.}
In the partition graph, two Ferrers diagrams are adjacent if one can be obtained from the other by moving a single cell. Write $n=s(s+1)/2+q$ with $1\le q\le s$. We use coloured partitions of an integer $h\le\sqrt q$ to encode maximum-degree vertices when the offset $q$ lies in a product block and conjugate pairs when it lies in a square block. In each palette the allowed colours depend only on the part size modulo $4$. In each of two distinguished colours, we count the part sizes of odd multiplicity. The difference of these counts determines the degree profile, up to exchange of its entries for a conjugate pair. A cut along a shifted rectangle gives the map and its inverse. A variant makes conjugation explicit on the colours. Two injections compare the palettes and identify the complement of each image.

For a uniformly random maximiser, the profile and a centred residual weight fluctuate on the scales $h^{1/4}$ and $h^{3/4}$, respectively. We prove a joint local limit theorem with an error bound that decays at a Gaussian rate on the whole lattice. At fixed $n$, the profile determines the size of the component containing the vertex in the graph induced by the maximisers. We find the limiting law of the rescaled component size and a three-term expansion for the probability that a fixed number of independent uniform choices lie in the same component. The middle term records the merger of central profile classes at the last position in a block.

\smallskip
{\small\noindent\textbf{Keywords.} Partition graph, coloured partitions, Ferrers diagrams, degree maximisers, Jacobi triple product, local limit theorem, connected components.\par
\par}

\section{Introduction and main results}\label{intro}
A move transfers a corner cell to the end of another row, possibly a new one, and leaves a different Ferrers diagram. We count distinct neighbours. Among the partitions of $31$, six have the largest number of neighbours. The same holds for $35$. For $31$, the six induce a connected graph. For $35$, two of the six are isolated in the induced graph. These examples \cite[\S5]{stair} suggest two questions. What information survives when we replace a diagram by a smaller object? How much of the induced graph can we recover?

For $n\ge1$ write uniquely
\begin{equation}\label{decomp}
 T_s=\frac{s(s+1)}2,\qquad n=T_s+q,\qquad s\ge1,\quad 0\le q\le s.
\end{equation}
Call the vertices of maximum degree \emph{maximisers}. Their number depends only on $q$. Positive offsets form two families of consecutive blocks. Within each family only the position $h$, counted from zero, matters. Since $T_7=28$, the offsets for $31$ and $35$ are $3$ and $7$, respectively. Both have $h=1$.
\nextpage
\subsection{Two palettes}
Write $\M_n$ for the set of maximisers and $F(q)=|\M_{T_s+q}|$ for their number, independent of $s\ge\max(1,q)$. For $q=0$, the only maximiser is the staircase $(s,s-1,\ldots,1)$. For $q>0$, set $k=\lfloor\sqrt q\rfloor$. Table~\ref{tab:blocks} defines $R$ and $S$. In the square family every conjugation orbit has two members, so $S(h)$ counts orbits. For given $e,h$, we call $k,s$ admissible if $k\ge1$, $0\le h\le k-e$ and $s\ge q$, with $q$ as in the table.
\begin{center}
\begin{minipage}{.95\linewidth}
\captionof{table}{Offsets, positions and vertex counts in the two families indexed by $e$.}\label{tab:blocks}
\centering
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Block & $e$ & $q$ & Position & $F(q)=B_e(h)$\\\midrule
Product & 0 & $k(k+1)+h$ & $0\le h\le k$ & $R(h)$\\
Square & 1 & $k^2+h$ & $0\le h< k$ & $2S(h)$\\\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

A coloured partition is a finite multiset of pairs (positive part size, colour). A palette specifies the colours available for each size. For odd sizes, sizes congruent to $2$ modulo $4$ and multiples of $4$, respectively, the numbers of colours are
\[
             (6,1,3)\quad\text{for }R,\qquad
             (4,5,3)\quad\text{for }S.
\]
At weight two the product palette gives one way to colour a part of size $2$. Two units (parts of size $1$) take any two of six colours, with repetition and without regard to order. This gives $1+21=22$ colourings. The square palette gives $5+10=15$ colourings and therefore $30$ vertices.

\lead{The profile from two colours}
Let $L_1>\cdots>L_r>0$ be the distinct row lengths of a diagram, with multiplicities $m_1,\ldots,m_r$. Set $L_{r+1}=0$. In the profile $(\alpha,\beta)$, $\alpha$ counts the gaps $L_i-L_{i+1}>1$ and $\beta$ counts the row lengths occurring more than once. Write $o(\ell)$ for the number of part sizes of odd multiplicity in colour $\ell$. For two distinguished colours $X_*,Y_*$, set $d=o(X_*)-o(Y_*)$. Our bijection (Theorem~\ref{thm:palette}) gives
\[
      \alpha-\beta=2d\quad(R),\qquad
      |\alpha-\beta|=|2d+1|\quad(S).
\]
Since $\alpha+\beta=2k-e$, this determines the profile in the first case and its unordered pair of entries in the second. In the second case the sign of $d$ records an auxiliary zero that cannot appear as a part. Two explicit injections give $S(h)<R(h)<2S(h)$ for $h>0$.

\lead{A random vertex}
For $q>0$, write the profile of a maximiser as $(k+j,k-e-j)$, where $j$ is a signed integer. Removing the staircases of lengths $k+j$ and $k-e-j$ leaves total weight $u=h-j(j+e)$. Let $I$ be the weight on the first side. For a uniformly random maximiser, as $h\to\infty$,
\[
 \left(\frac{j+e/2}{h^{1/4}},\frac{I-u/2}{h^{3/4}}\right)
   \ \Longrightarrow\ (X,Y).
\]
Here $\Longrightarrow$ denotes convergence in distribution. The coordinates $X,Y$ are independent with common density $f(x)=c\exp(-\gamma x^2)$, where $\gamma=\pi\sqrt{2/3}$ and $c=\sqrt{\gamma/\pi}$. Theorem~\ref{thm:joint} gives a local estimate even in the tails. For a uniformly random colouring, $d/h^{1/4}$ also converges in law to $X$.
\nextpage

\lead{Components}
Put $a=h^{1/4}$ and let $K$ be the component containing the sampled vertex in the graph induced by $\M_n$. Then $a|K|/|\M_n|$ converges in law to $f(X)$. Two vertices chosen independently and uniformly lie in the same component with probability asymptotic to $c/(\sqrt2\,a)$. At the last position in a block a merger adds a term of order $a^{-2}$. The term of order $a^{-3}$ is common to all positions in both families. Theorem~\ref{thm:collision} gives all three constants for any fixed number of choices. Proposition~\ref{prop:cost} shows that a single ordinary move can change the colouring by $\Theta(\sqrt h)$ in multiplicity distance, motivating the question in Section~\ref{endsec}. Section~\ref{sec:averages} gives averages of the counts and limiting distributions of their logarithms as $q$ or $n$ varies.

For $h=0,1,2,\ldots$ the sequences begin
\[
\begin{aligned}
 R\colon&\quad 1,\ 6,\ 22,\ 68,\ 187,\ 470,\ 1106,\ 2468,\ 5270,\ldots\\
 S\colon&\quad 1,\ 4,\ 15,\ 44,\ 119,\ 292,\ 680,\ 1496,\ 3168,\ldots
\end{aligned}
\]
To read off $F(q)$ for $k^2\le q\le(k+1)^2-1$, concatenate the first $k$ terms of $2S$ and the first $k+1$ terms of $R$.

\subsection{Previous work and scope}
The OEIS lists the maximum degree and the number of partitions attaining it as \oeis{366429} and \oeis{366461}, respectively \cite{oeis}. For the degree and extremal profiles, see \cite{degree1,degree2,early}. The staircase construction specialises Briand's bijection \cite[Lemma~8]{briand}. Zixuan He \cite[Theorems~1 and~3, Corollary~2]{he} counted maximisers via quadruples of partitions and determined the self-conjugate ones. The subsequent paper \cite{stair} identifies the induced graph for every admissible staircase size at fixed offset and gives the blocks in Table~\ref{tab:blocks}.

Conjecture~6.1 of \cite{stair} concerns the graph as the offset varies at fixed position. Two proofs have been posted, both listed as unrefereed. Eriksson \cite[Theorem~1.1 and Remark~1.2]{erik} describes the graph before the last position, its connected components and the exceptional edges at that position. ZMD Math Lab \cite[\S\S3--5]{zmd} describes the clique completions and gives a generating function for the numbers of ordinary edges. JuryBu \cite{jury} provides a Lean formalisation for the pair graph. Section~\ref{sec:components} proves the structural facts needed here.

The shifted cut in Section~\ref{sec:rect} belongs to the bijective theory of Jacobi's triple product, surveyed by Pak \cite[\S\S6.2.1--6.2.2 and historical notes]{pak}. For the Sylvester--Wright bijection see also Wright \cite{wright} and the signed length formulation in \cite[Lemma~2.6]{chern}. We combine that cut with a choice of orbit representative and pairs of equal parts in two colours. This connects the classical length difference to the degree profile. Other periodic colour restrictions occur, for instance, in Mauth's study of partitions with a second colour on multiples of a given integer \cite{mauth}.

For random multipartitions, Dong et al.~\cite[Corollary~2.16]{dong} prove concentration of the weights of the individual partitions around equal shares. Here the profile determines the random total weight of the residual quadruple. We track the profile and the centred weight of its first two entries at individual lattice points. For ordinary partitions, see Ayyer and Sinha \cite{ayy} on core sizes and Bhowmik and Tsai \cite{bt} on local laws for hook counts. Our exact probabilities permit direct estimates from partition coefficients.
\nextpage
}
\section{Staircase coordinates}\label{sec:stairs}
A partition $P$ is a weakly decreasing list of positive integers, possibly empty. Write $|P|$ for its sum, $P'$ for its transpose, $\nu(P)$ for its number of distinct sizes, and $\delta_r=(r,\ldots,1)$ for the staircase, with $\delta_0=\vv$. We pad partitions with zeros in comparisons. The diagram of $P$ has cells $(i,t)$ with $1\le t\le P_i$, rows numbered from the top. Write
\[
 \D(P,Q)=\sum_{i\ge1}|P_i-Q_i|
\]
for the size of the symmetric difference of the two diagrams. Extend $\D$ to tuples by summing over coordinates. In the simple graph $G_n$, two partitions of $n$ are adjacent if and only if $\D=2$. This is exactly the move in Section~\ref{intro}. Conjugation transposes the diagram.

\subsection{The degree and the first staircase}
Suppose $\lambda=(L_1^{m_1},\ldots,L_r^{m_r})$ in the notation of Section~\ref{intro}. Put $g_i=L_i-L_{i+1}$. In \cite[Proposition~3.6]{early} the numbers of unit gaps and of sizes occurring once are subtracted from $r(r+1)$. Counting their complements gives the formula of \cite[Proposition~2.6]{degree1} and \cite[Theorem~2.2]{degree2},
\begin{equation}\label{degree}
 \deg\lambda=r(r-1)+\alpha+\beta,\qquad
 \alpha=\#\{i:g_i>1\},\quad\beta=\#\{i:m_i>1\}.
\end{equation}
Indeed, deleting the corner in the last row of length $L_i$ gives a predecessor of size $n-1$ with $d_i=r-1+\one_{m_i>1}+\one_{g_i>1}$ distinct sizes. It has $d_i+1$ extensions, one at the first row of each length and one in a new row. Exactly one returns to $\lambda$. Each neighbour has a unique common predecessor with $\lambda$, namely their intersection. Summing the $d_i$ proves \eqref{degree}.

Since $T_r\le n$, we have $r\le s$. For $r<s$, the degree is at most $r(r+1)\le s(s-1)$. Equality requires $r=s-1$ and every gap and multiplicity to be at least two. For $s\ge2$, this requires at least $4T_{s-1}>T_s$ cells, ruling out equality at $q=0$. For $q>0$, adding $q$ cells to the top row of $\delta_s$ gives degree $s(s-1)+1$. Thus every maximiser has $s$ distinct sizes. This is immediate for $s=1$.

\begin{lemma}[Staircase map {\cite{briand,he,stair}}]\label{lem:st}
If $0\le w\le r$, diagrams of size $T_r+w$ with $r$ distinct row lengths are in bijection with pairs of partitions $(U,V)$ of total weight $w$. Their profile is $(\nu(U),\nu(V))$. Conjugating the diagram exchanges $U$ and $V$. The inverse map is
\begin{equation}\label{st}
 \St_r(U,V)=(\delta_r\sqcup V)+U',
\end{equation}
where $\sqcup$ sorts the multiset union of rows and $+$ adds rows term by term.
\end{lemma}
\begin{proof}
Given a diagram, put $g_j-1$ copies of $j$ in $U$ and $m_i-1$ copies of $r+1-i$ in $V$. Expanding $\sum m_i L_i$ gives
\[
 w=|U|+|V|+\sum_{1\le i\le j\le r}(m_i-1)(g_j-1).
\]
A nonzero product with $i\le j$ would give $|U|+|V|\ge(r+1-i)+j\ge r+1$. \nextpage
\noindent Conversely, in any pair of total weight $w$, all parts are at most $r$. Their multiplicities determine $g_j$ and $m_i$. The same bound forces every cross term to vanish, so the lengths $L_i=\sum_{j=i}^r g_j$ give a diagram of the required size.

To see \eqref{st} geometrically, let $M_P$ be the largest part of $P$, or zero if $P=\vv$. Since $M_U+M_V\le r$, the first $M_U$ staircase rows are longer than every row inserted from $V$. They retain their positions. Adding $U'$ widens row $i$ there by $\sum_{j\ge i}(g_j-1)$. In column $t$, inserting $V$ adds $V'_t$ cells below the staircase. The two additions are transposes of the same construction, proving the exchange rule. This is Briand's map with inputs $(U',V')$ and includes the empty pair for $r=0$.
\end{proof}

\subsection{The second staircase}
By \eqref{degree} and Lemma~\ref{lem:st}, maximising the degree of $\St_s(U,V)$ amounts to maximising $\nu(U)+\nu(V)$ at total weight $q$. The minimum weight for a sum $t$ of distinct-size counts is
\[
 w(t)=\min_{\alpha+\beta=t}(T_\alpha+T_\beta),\qquad
 w(2k)=k(k+1),\quad w(2k-1)=k^2\quad(k\ge1),
\]
with $w(0)=0$. Moving one unit from the larger count to the smaller decreases the weight whenever they differ by at least two. For $t>0$ any surplus may be put on the unique largest row of a nonempty staircase. Thus the largest sum $\rho(q)$ and the maximum degree $\Delta_n$ satisfy
\begin{equation}\label{rho}
 \rho(q)=\max\{t:w(t)\le q\}=\lfloor\sqrt{4q+1}\rfloor-1,\qquad
 \Delta_n=s(s-1)+\rho(q).
\end{equation}
This recovers the maximum in \cite[Theorem~3.7]{degree2}. A profile $(\alpha,\beta)$ is attained by a maximiser precisely when $\alpha+\beta=\rho(q)$ and $T_\alpha+T_\beta\le q$, by the same construction \cite[Theorem~5.3]{degree2}. The expression for $\Delta_n$ is also equivalent to the formula of Pontus von Brömssen in \oeis{366429}~\cite{oeis}.

\begin{prop}[Profile counts {\cite{he,stair}}]\label{prop:profiles}
Take $q>0$ and use Table~\ref{tab:blocks}. The maximisers correspond bijectively to labels $(j,Q)$ with $j\in\Z$ and $Q=(A,B,C,D)$ an ordered quadruple of partitions of total weight $|Q|=u_j\ge0$, where
\begin{align}
 \alpha&=k+j,\qquad \beta=k-e-j,\qquad
 u_j=q-T_\alpha-T_\beta=h-j(j+e),\label{profile}\\
 U&=\St_\alpha(A,B),\qquad V=\St_\beta(C,D),\qquad
 \lambda=\St_s(U,V).\label{double}
\end{align}
Write $p_r(v)$ for the number of ordered $r$-tuples of partitions of total weight $v$. Thus $p_r(0)=1$, and we set $p_r(v)=0$ unless $v$ is a nonnegative integer. Then
\begin{equation}\label{masses}
 B_e(h)=\sum_{j\in\Z}p_4(u_j),\qquad
 \lambda'\longleftrightarrow(-j-e,C,D,A,B).
\end{equation}
\end{prop}
\begin{proof}
The maximal sum is $\rho(q)=2k-e$, giving \eqref{profile}. A negative profile entry would require $j(j+e)\ge(k+1)(k+1-e)>h$. Since $T_{\alpha+1}+T_\beta\ge w(\rho(q)+1)>q$, we have $u_j<\alpha+1$. By symmetry $u_j\le\min(\alpha,\beta)$, forcing $u_j=0$ if either count is zero. Hence Lemma~\ref{lem:st} applies in both directions at both stages of \eqref{double}. Its exchange rule gives the conjugate label.
\end{proof}
\nextpage
\par\vspace{5pt}\noindent\begin{minipage}{\linewidth}\centering\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>={Stealth[length=2.1mm]},line cap=round]
\tikzset{cell/.style={draw=grid,line width=.42pt},edge/.style={draw=ink,line width=.7pt}}
\begin{scope}[x=.315cm,y=-.315cm]
\foreach \i/\m in {1/10,2/8,3/7,4/5,5/4,6/3,7/2,8/2,9/1,10/1,11/1}{
 \foreach \j in {1,...,\m}{
 \pgfmathtruncatemacro{\v}{\i+\j}
 \ifnum\v<10 \draw[cell,fill=white] (\j-1,\i-1) rectangle (\j,\i);
 \else\ifnum\i<4 \draw[cell,fill=sea] (\j-1,\i-1) rectangle (\j,\i);
 \else\draw[cell,fill=clay] (\j-1,\i-1) rectangle (\j,\i);\fi\fi
 }}
\node[teal] at (9,3.8){$U'$};
\node[ochre] at (3.8,9.3){$V$};
\end{scope}
\draw[->,edge] (3.48,-1.47) -- (4.06,-1.47) |- (4.95,-.47);
\draw[->,edge] (4.06,-1.47) |- (4.95,-2.61);
\foreach \z in {0,-2.14}{
\begin{scope}[shift={(5.23,\z)},x=.42cm,y=-.42cm]
\foreach \x/\y in {0/0,0/1,1/0}{\draw[cell,fill=white] (\x,\y) rectangle ++(1,1);}
\ifdim\z pt<0pt \draw[cell,fill=clay] (0,2) rectangle ++(1,1);\else\draw[cell,fill=sea] (2,0) rectangle ++(1,1);\fi
\end{scope}}
\node[anchor=west] at (6.72,-.48){$U=(3,1)$};
\node[anchor=west] at (6.72,-2.62){$V=(2,1,1)$};
\foreach \y in {-.47,-2.61}{\draw[edge,->] (9.08,\y)--(10.24,\y) node[midway,above,teal,font=\scriptsize] {$\delta_2$};}
\node[anchor=west] at (10.46,-.47){$(A,B)=((1),\varnothing)$};
\node[anchor=west] at (10.46,-2.61){$(C,D)=(\varnothing,(1))$};
\end{tikzpicture}
\par\captionof{figure}{Two successive decompositions at $s=q=8$. In each diagram the unshaded staircase is the base. Green cells extend rows and orange cells extend columns. Each arrow labelled $\delta_2$ removes that staircase, leaving one cell on each side.}\label{fig:stair}\end{minipage}\par\vspace{4pt}

\noindent In Figure~\ref{fig:stair} the partition $(10,8,7,5,4,3,2,2,1,1,1)$ of $44$ has profile $(2,2)$. The two outside additions give $U=(3,1)$ and $V=(2,1,1)$. Thus $k=h=2$, $e=j=0$ and $u_j=2$. Removing $\delta_2$ on each side gives $((1),\vv,\vv,(1))$. This profile has $p_4(2)=14$ members. The profiles $(3,1)$ and $(1,3)$ each have $p_4(1)=4$, giving $22$ in all.

For $e=0$, a vertex is self-conjugate if and only if $j=0$ and $(A,B)=(C,D)$. There are $p_2(h/2)$ such vertices and $(R(h)+p_2(h/2))/2$ orbits. For $e=1$, no integer satisfies $j=-1-j$. We use the unique member with $j\ge0$ to represent the orbit. In particular $R(0)=S(0)=1$ while $B_1(0)=2$.

\subsection{Why the first map preserves the metric}
We recall the argument of \cite[Lemmas~4.1--4.2]{stair}. For any two maximising pairs $(U,V)$ and $(W,Z)$ at the same offset,
\begin{equation}\label{iso}
 \D(\St_s(U,V),\St_s(W,Z))=\D(U,W)+\D(V,Z).
\end{equation}
For $q>0$, put $t=\rho(q)$. Removing any part $m$ from either entry of a maximising pair leaves at least $t-1$ distinct sizes in total. Hence $m<w(t+1)-w(t-1)=t+1$ and $q-m\ge w(t-1)\ge t-1\ge m-1$. Thus $2m\le q+1$.

A cell $(i,l)$ added on the right by $U$ and below by $Z$ would require
$s+2\le i+l\le M_U+M_Z\le q+1$, which is impossible. The other cross-intersection is excluded in the same way. Comparing the right additions row by row gives $\D(U',W')=\D(U,W)$. Comparing the lower ones by columns gives the second term. For $q=0$, both sides of \eqref{iso} vanish. Thus the induced graph is isomorphic to the graph $H(q)$ on maximising pairs with adjacency at total distance two.

The maximality assumption matters. At $s=q=2$ the pairs $((2),\vv)$ and $(\vv,(2))$ have distance four. Their images $(3,2)$ and $(2,2,1)$ have distance two, as the additions share the cell $(2,2)$ \cite[\S4]{stair}.
\nextpage

\section{A rectangle and two distinguished colours}\label{sec:rect}
The aim is to store both $j$ and the quadruple $Q$ in a single coloured partition. We start with a geometric cut. All subsequent operations act only on multiplicities.

\subsection{The shifted cut}
\begin{lemma}[Shifted rectangle]\label{lem:rect}
Fix $e\in\{0,1\}$. Pairs $(j,P)$, with $j$ an integer and $P$ a partition, correspond bijectively to pairs of finite sets $X\subseteq\{1+e,3+e,\ldots\}$ and $Y\subseteq\{1-e,3-e,\ldots\}$. Under this correspondence,
\begin{equation}\label{rect}
 \#X-\#Y=j,\qquad \sum X+\sum Y=2|P|+j(j+e).
\end{equation}
\end{lemma}
\begin{proof}
With zero padding, let $r$ count the indices $i\ge1$ for which $P_i\ge i-j$. They form an initial segment since $P_i-i$ is strictly decreasing. Put $t=r-j$. If $j>0$, the first $j$ indices qualify, so in all cases $t\ge0$. Since $P_{r+1}\le t$, removing the top left $r\times t$ rectangle leaves two diagrams. Read off the row lengths on its right and the column heights below it, including zeros,
\[
 L_i=P_i-t\quad(1\le i\le r),\qquad H_l=P'_l-r\quad(1\le l\le t).
\]
Add the staircases $(r-1,\ldots,0)$ and $(t-1,\ldots,0)$, respectively, and set
\begin{equation}\label{lists}
 X_i=2(L_i+r-i)+1+e,\qquad
 Y_l=2(H_l+t-l)+1-e.
\end{equation}
The lists are strictly decreasing. Their total is
$2(|P|-rt)+r^2+t^2+e(r-t)$, proving \eqref{rect}.

Conversely, sort the sets in decreasing order, take $r=\#X$, $t=\#Y$ and $j=r-t$. Subtract the constants, halve, then remove the staircases. Successive differences before removing the staircases are at least one, and the final values are nonnegative. Thus $L,H$ are weakly decreasing and nonnegative. Form rows $t+L_i$ followed by the rows of $H'$, omitting zeros. The lower rows have length at most $t$, so the same cut is recovered.
\end{proof}

If $r=0$, the lower diagram alone gives $P$ and $j=-t$. If $t=0$, only the right diagram contributes and $j=r$. For $P=\vv$, the side lengths of the rectangle are $\max(j,0)$ and $\max(-j,0)$. We need negative labels in the product family and allow them in the square family for the generating function in Proposition~\ref{prop:marks}.

For the classical construction see \cite[\S6.2.2]{pak} and, for $e=0$, \cite[Lemma~2.6]{chern}. The weights in \eqref{lists} adapt the construction to our palettes. When $j=0$, the cut is the Durfee square and the lists $(L_i+r-i)$ and $(H_l+t-l)$ are the arm and leg lengths in Frobenius coordinates.
\nextpage

\par\vspace{5pt}\noindent\begin{minipage}{\linewidth}\centering\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>={Stealth[length=2mm]}]
\begin{scope}[x=.68cm,y=-.68cm]
\foreach \i/\n in {1/5,2/4,3/2,4/1}{
 \foreach \j in {1,...,\n}{
 \ifnum\i=4 \def\shade{clay}\else\ifnum\j>2\def\shade{sea}\else\def\shade{fog}\fi\fi
 \draw[fill=\shade,draw=grid,line width=.55pt](\j-1,\i-1) rectangle (\j,\i);}}
\draw[ink,very thick] (0,0) rectangle (2,3);
\node[ink] at (1,1.5){\colorbox{fog}{$3\times2$}};
\foreach \i/\x in {1/3,2/2,3/0}{\node[teal] at (5.5,\i-.5){$\x$};}
\node[teal] at (5.5,-.49){$L$};
\node[ochre] at (-.43,4.52){$H$};
\node[ochre] at (.5,4.52){$1$};
\node[ochre] at (1.5,4.52){$0$};
\end{scope}
\draw[grid] (4.38,.35)--(4.38,-3.15);
\node[anchor=west,teal,font=\sffamily\small\bfseries] at (4.77,.1){Row lengths};
\node[anchor=west] at (4.77,-.48){$(3,2,0)+(2,1,0)=(5,3,0)$};
\node[anchor=west,teal] at (4.77,-1.03){$\times\,2\,+\,2\quad\longrightarrow\quad X=(12,8,2)$};
\node[anchor=west,ochre,font=\sffamily\small\bfseries] at (4.77,-1.82){Column heights};
\node[anchor=west] at (4.77,-2.36){$(1,0)+(1,0)=(2,0)$};
\node[anchor=west,ochre] at (4.77,-2.92){$\times\,2\quad\longrightarrow\quad Y=(4,0)$};
\draw[grid] (10.53,.35)--(10.53,-3.15);
\node[anchor=west,font=\sffamily\small\bfseries,ink] at (10.87,.1){Remove zero};
\node[anchor=west,font=\sffamily\small\bfseries,ink] at (10.87,-.39){and exchange};
\node[anchor=west,ochre] at (10.87,-1.37){$X_0=(4)$};
\node[anchor=west,teal] at (10.87,-2.03){$Y_0=(12,8,2)$};
\node[anchor=west,ink] at (10.87,-2.92){$d=1-3=-2$};
\end{tikzpicture}
\par\captionof{figure}{The cut of $P=(5,4,2,1)$ at $j=1$ and $e=1$. The last column below the rectangle has height zero, so the corresponding entry of $Y$ is $0$. We remove it and exchange the sets before inserting pairs of equal parts.}\label{fig:cut}\end{minipage}\par\vspace{4pt}

\subsection{An equivalent description of the cut}
We can also read off the cut from a set of occupied integers. This description will be useful when a single cell moves. Call the integers $b_i=j+P_i-i$ ($i\ge1$) occupied and all others vacant. Since $b_i=j-i$ for all large $i$, the two sets below are finite.
\begin{lemma}\label{lem:position}
The sets in \eqref{lists} are
\[
 \begin{split}
 X&=\{2v+1+e:v\ge0\text{ is occupied}\},\\
 Y&=\{2m+1-e:m\ge0,\ {-m-1}\text{ is vacant}\}.
 \end{split}
\]
\end{lemma}
\begin{proof}
The first $r$ occupied positions are nonnegative and equal $L_i+r-i$. The vacant positions in increasing order are
\[
                   j+l-1-P'_l,\qquad l\ge1.
\]
Indeed, for $P_{i+1}<l\le P_i$ we have $P'_l=i$, so the list fills exactly the open interval between $b_{i+1}$ and $b_i$. For positions above $b_1$, take $i=0$ and $P_0=+\infty$. For $l\le t$, $P'_l\ge r$ and the vacant position is negative. For $l>t$ we have $P'_l\le r$ and it is nonnegative. Substituting the first $t$ vacancies for $-m-1$ gives the entries $Y_l$ in \eqref{lists}.
\end{proof}

In Figure~\ref{fig:cut} the occupied positions start with $5,3,0,-2,-4,-5,\ldots$.
The negative vacancies are $-3,-1$. When $e=1$, these correspond to $4,0$. In general a zero appears exactly when $e=1$, $t>0$ and $H_t=0$, or equivalently when $-1$ is vacant in the square construction. Zero can occur only in the auxiliary set $Y$. No coloured partition contains a part of size zero.

For example, the empty diagram and $j=-1$ give $r=0$, $t=1$. At $e=1$, the result is $X=\varnothing$, $Y=\{0\}$. This negative label is needed in Proposition~\ref{prop:marks}, which counts all labels, whereas the orbit map below starts with the nonnegative label.
\nextpage

\subsection{The forward and inverse maps}
Let $\CalC_e(h)$ denote the set of coloured partitions of $h$ in the palette of Table~\ref{tab:pal}. For a colour $\ell$, let $m_t(\ell)$ be the multiplicity of size $t$ in $\ell$ and put $o(\ell)=\#\{t:m_t(\ell)\text{ is odd}\}$. Even sizes can contribute to $o(\ell)$ since the parity test concerns multiplicities.
\begin{center}
\begin{minipage}{.93\linewidth}
\captionof{table}{Allowed sizes in each colour. Distinct colours in the same row have the same allowed sizes.}\label{tab:pal}
\centering
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Colour & Product $(e=0)$ & Square $(e=1)$\\\midrule
$A_0$& odd & odd\\
$B_0,C_0$ & $t\notequiv2\pmod4$ & $t\notequiv0\pmod4$\\
$D$ & all & all\\
$X_*,Y_*$ & odd & even\\\bottomrule
\end{tabular*}
\end{minipage}
\end{center}
\begin{thm}[Two distinguished colours]\label{thm:palette}
For all admissible $k,s$, the colourings in $\CalC_0(h)$ encode the maximisers in $\M_{T_s+q}$ bijectively in the product family. In the square family those in $\CalC_1(h)$ encode their conjugation orbits bijectively. With $d=o(X_*)-o(Y_*)$, the label and profile of the encoded vertex (for squares, the representative with $j\ge0$) satisfy
\[
\begin{array}{c|cc}
     & j & \text{profile imbalance}\\\hline
 e=0 & d & \alpha-\beta=2d\\
 e=1 & \max(d,-1-d) & |\alpha-\beta|=|2d+1|.
\end{array}
\]
\end{thm}
At $h=0$, the colouring is empty. Individual colours may be empty at any weight.

\begin{proof}
Start with $(j,A,B,C,D)$ from \eqref{double}, with $j\in\Z$ for products and $j\ge0$ for squares. Retain the odd parts of $A$ as $A_0$. Halve its even parts to form $P$. Apply Lemma~\ref{lem:rect}, then~put
\[
 (X_0,Y_0)=
 \begin{cases}
 (Y\setminus\{0\},X)&0\in Y,\\
 (X,Y)&0\notin Y.
 \end{cases}
\]
Use $X_0,Y_0$ as the initial contents of $X_*,Y_*$, respectively. For each part $2t$ of $B$ with $t\equiv1-e\pmod2$, add two copies of $t$ to $X_*$. Do the same from $C$ into $Y_*$. The untouched parts of $B,C$ form $B_0,C_0$. Keep $D$ unchanged. Formula~\eqref{rect} shows that the resulting weight is $|Q|+j(j+e)=h$, where $|Q|$ is the total weight of the quadruple.

Adding pairs preserves the parity of every multiplicity. Thus $d=j$ unless a zero was removed ($e=1$), in which case $d=-1-j$. For $e=1$, precisely the latter case gives $d<0$. This recovers the choice of exchange and proves the profile formula.

To invert, split off pairs of equal parts in $X_*$ and $Y_*$, placing a part $2t$ back in $B$ or $C$ for each pair of $t$'s. The unpaired sizes give $X_0,Y_0$. If $e=1$ and $d<0$, restore $(X,Y)=(Y_0,X_0\cup\{0\})$. Otherwise take $(X,Y)=(X_0,Y_0)$. Lemma~\ref{lem:rect} returns $j,P$. Doubling $P$ and adjoining $A_0$ restores $A$. Since $u_j=|Q|\ge0$, the label is feasible by Proposition~\ref{prop:profiles}.
\end{proof}
\nextpage

\subsection{Two round trips}
In the examples, the order of the colours is $(A_0,B_0,C_0,D,X_*,Y_*)$. The subscript $0$ distinguishes the retained parts from the original entries of $Q$.

\lead{Product block, negative label}
Take $s=q=99$, $k=h=9$ and $j=-1$. Thus $n=5049$ and $(\alpha,\beta)=(8,10)$. Start with the diagram $\St_{99}(U,V)$ specified by
\[
 U=(10,8,7,6,4,3,2,2,1),\qquad V=(10,9,\ldots,2,1,1).
\]
In $U$, the gaps of size two occur after the first and fourth distinct lengths, and the length $2$ repeats. In $V$, only the length $1$ repeats. Consequently
\[
 Q=((4,1),(2),\vv,(1)),\quad u_j=8,\quad P=(2).
\]
The cut has $r=1,t=2$, with $L=(0)$ and $H=(0,0)$. It gives $X=(1)$ and $Y=(3,1)$. The part $2$ of $B$ contributes two more units to $X_*$. The result is
\[
             ((1),\vv,\vv,(1),(1,1,1),(3,1)).
\]
To reverse, the three units in $X_*$ give one pair and one singleton. The pair restores $B=(2)$, leaving $d=1-2=-1$. No zero can occur for $e=0$. From $X=(1),Y=(3,1)$, removing the shifts and staircases recovers $L=(0), H=(0,0)$. The rectangle alone gives $P=(2)$. Doubling and restoring the odd unit gives $A=(4,1)$. Formula~\eqref{double} returns the displayed pair and the initial diagram.

\lead{Square block, a deleted zero}
Take $k=31$, $h=30$, $s=q=991$. The chosen member of the pair has label
\[
 j=1,\quad Q=((10,8,4,2),(4),\vv,\vv),\quad
 (\alpha,\beta)=(32,29),\quad u_j=28.
\]
Thus $U=\St_{32}(A,B)$ and $V=\delta_{29}$. The cut of Figure~\ref{fig:cut} gives $(X,Y)=((12,8,2),(4,0))$. Removing zero and exchanging gives $((4),(12,8,2))$. The part $4$ of $B$ supplies two parts of size $2$ to $X_*$. The result is
\[
           (\vv,\vv,\vv,\vv,(4,2,2),(12,8,2)).
\]
The inverse restores $B=(4)$ and leaves $d=1-3=-2$. Since $d<0$, we restore $X=(12,8,2)$ and $Y=(4,0)$, so $j=3-2=1$. Subtraction and halving give $(5,3,0)$ and $(2,0)$. Removing $(2,1,0)$ and $(1,0)$ gives $(3,2,0)$ and $(1,0)$. Thus $P=(5,4,2,1)$ and we recover exactly $A$, then $U,V$. The other member has label $-2$ with $(A,B)$ and $(C,D)$ exchanged. It has the same colouring because the map first selects the member with nonnegative label.
\nextpage

\section{Refinements and injections}\label{sec:marks}
\subsection{Conjugation on the colours}\label{sec:conj}
For squares, attach an orientation bit to the colouring to specify a vertex. Conjugation flips this bit. For products, conjugation acts by decoding, replacing $(j,A,B,C,D)$ by $(-j,C,D,A,B)$ and encoding again. Consider the following variant. Write $\Phi$ for the product map of Theorem~\ref{thm:palette} and $\tau$ for the map that exchanges the colours $X_*$ and $Y_*$ as a whole. Define
\[
 \widetilde\Phi(\lambda)=
 \begin{cases}
  \Phi(\lambda)& j\ge0,\\
  \tau\Phi(\lambda')&j<0.
 \end{cases}
\]
The map $\widetilde\Phi$ is again a bijection. Call the vertices with a given label $j$ a layer. For $j<0$, conjugation maps layer $j$ bijectively onto layer $-j$. The image of layer $-j$ under $\Phi$ is the set of colourings with $d=-j$, which $\tau$ maps bijectively onto those with $d=j$. Thus for $d\ne0$, conjugation acts on the new colourings as $\tau$. On the central layer $j=0$ both encodings coincide.

Even at weight two, no permutation of colours at each size can realise conjugation. Considering two units of the same colour shows that the permutation on the six unit colours must be an involution. With $\mu$ fixed colours and $t$ transpositions we have $\mu+2t=6$. Including the unique colouring of a single part $2$ in $D$ gives $\binom{\mu+1}2+t+1\ge4$ fixed colourings, whereas there are only $p_2(1)=2$ self-conjugate vertices.

\lead{A direct rule when $d=0$}
We can act on the product colours without reconstructing the four decoded partitions. In $X_*$ and $Y_*$, split off all pairs of equal parts. Write $b_X(t),b_Y(t)$ for the numbers of pairs of size $t$. The remaining singletons form sets $X_0,Y_0$ of equal cardinality. The three exchanges below act on disjoint data. In each, read all old values before making any replacements.

\begin{enumerate}[leftmargin=9.5mm,label=\textup{(\roman*)}]
\item Exchange $A_0$ with the odd parts of $C_0$.
\item For $t\notequiv2\pmod4$, exchange $m_t(B_0)$ and $m_t(D)$. For odd $t$, exchange $b_X(t)$ and $m_{2t}(D)$.
\item Exchange the two partitions $P_A$ and $P_C$ described below, then re-encode the results in the same formats.
\end{enumerate}
Here $P_A$ is given in Frobenius coordinates. Its arms are $(x-1)/2$ for $x\in X_0$ and its legs are $(y-1)/2$ for $y\in Y_0$, each in decreasing order. The other partition $P_C$ is given by
\[
 m_t(P_C)=
 \begin{cases}
  b_Y(t) & t\text{ odd},\\
  m_{2t}(C_0) & t\text{ even}.
 \end{cases}
\]
The new singletons in $X_*$ and $Y_*$ are $2a+1$ and $2b+1$, respectively, where $a$ runs over the arms of the original $P_C$ and $b$ over its legs. The odd rows of the original $P_A$ supply the new pairs in $Y_*$ and its even rows supply the new parts of $C_0$ after doubling. Finally recombine the singletons with the pairs in their respective colours.

\nextpage
\noindent To verify the rule, note that (i) exchanges the odd parts of $A$ and $C$, and (ii) interchanges $B$ and $D$ size by size. At $j=0$, Lemma~\ref{lem:rect} is the Frobenius map. Hence $P_A$ and $P_C$ record the even parts of $A$ and $C$, respectively, after halving. Thus (iii) exchanges these parts. The result is $\Phi(0,C,D,A,B)=\Phi(\lambda')$ by \eqref{masses}. The rule is an involution even when some inputs are empty.
\lead{Example}
Suppose $X_*=Y_*=(1)$ and the other colours are empty. Then $d=0$, $P_A=(1)$ and $P_C=\vv$. The two singleton units turn into a pair of units in $Y_*$, leaving $X_*$ empty. Applying the rule again restores the two singletons. If instead $X_*=Y_*=(1,1)$, then $P_A=\vv$ and $P_C=(1)$. The $X_*$ pair gives a part $2$ in $D$, and $P_C$ gives one singleton in each distinguished colour. The weight remains four in this second example.

A colouring is fixed if and only if the two inputs of each exchange are equal, with $P_A$ and $P_C$ compared as partitions. A pair and a singleton of the same size are treated separately.

\subsection{Marking the profile}
Let $f_m(x)=\prod_{i\ge1}(1-x^{mi})$ and let $G_e(x,z)$ be the sum of $x^h z^d$ over $\bigcup_{h\ge0}\CalC_e(h)$. Write $\mathcal R(x)=\sum_{h\ge0}R(h)x^h$ and $\mathcal S(x)=\sum_{h\ge0}S(h)x^h$. We use formal power series in $x$ with Laurent polynomial coefficients in $z$.
\begin{prop}\label{prop:marks}
With $f_m=f_m(x)$ we have
\begin{align}
 G_e(x,z)&=\frac{f_2}{f_1^4}
  \prod_{\substack{t\ge1\\t\equiv1-e\ (\mathrm{mod}\ 2)}}(1+zx^t)(1+z^{-1}x^t),\label{marked}\\
 (1+z^{-1})^eG_e(x,z)&=\frac{1}{f_1^4}\sum_{j\in\Z}z^j x^{j(j+e)},\label{bit}\\
 \mathcal R(x)&=\frac{f_2^5}{f_1^6 f_4^2},\qquad
 \mathcal S(x)=\frac{f_4^2}{f_1^4 f_2}.\label{prod}
\end{align}
\end{prop}
\begin{proof}
Remove the singletons and return the pairs to $B$ and $C$. The four lists $A_0,B,C,D$ have generating function $f_2/f_1^4$ since $A_0$ has only odd parts. Including the singleton factors gives \eqref{marked}. Allow a zero in $Y$ when $e=1$, without exchanging the lists. This supplies $1+z^{-1}$. The singletons now range over all pairs $X,Y$ of Lemma~\ref{lem:rect}, with $z$-exponent $\#X-\#Y=j$. Summing over $P$ supplies $1/f_2$ for the doubled parts, proving \eqref{bit}. Setting $z=1$ in \eqref{marked} and using $1+x^t=(1-x^{2t})/(1-x^t)$ gives \eqref{prod}.
\end{proof}
\nextpage
\lead{Fixed differences}
Put $g_e(h,d)=[x^hz^d]G_e$. Since the product in \eqref{marked} is invariant under $z\mapsto z^{-1}$, we have $g_e(h,d)=g_e(h,-d)$. By \eqref{bit},
\[
 g_0(h,d)=p_4(h-d^2),\qquad
 g_1(h,j)+g_1(h,j+1)=p_4(h-j(j+1)).
\]
The square orbits with representative label $j\ge0$ split into $d=j$ and $d=-1-j$. Symmetry and downward recursion starting beyond the finite support give
\begin{equation}\label{alternating}
 g_1(h,d)=\sum_{r\ge |d|}(-1)^{r-|d|}\,p_4(h-r(r+1)).
\end{equation}
For instance, at $h=2$, the values at $d=-1,0,1$ are $1,13,1$. Of the $15$ orbits, $14$ have representative $j=0$ and one has representative $j=1$.

\lead{Further marks}
Set $w_{t,\ell}=x^t\kappa_\ell\omega_{t\bmod4}$ to record the number of parts of each colour $\ell$ and in each residue class modulo $4$. For an allowed size $t$ and colour $\ell$, use the factor
\[
 \frac{1+z^{\pm1}w_{t,\ell}}{1-w_{t,\ell}^2}\quad(\ell=X_*,Y_*),
 \qquad \frac{1}{1-w_{t,\ell}}\quad\text{otherwise},
\]
with the plus sign for $X_*$. Setting all $\kappa_\ell$ equal marks the total number of parts. If $L_t$ is the product over allowed colours at size $t$, replacing $L_t$ by $1+y(L_t-1)$ marks the number of distinct sizes across all colours. Each size that occurs receives exactly one factor $y$.

On the vertex side, write $I=|A|+|B|$, $J=|C|+|D|$. Then
\begin{equation}\label{weights}
 |U|-|V|=\frac{(2j+e)(2k-e+1)}2+I-J.
\end{equation}
To mark the four weights separately for a signed label, replace $f_1^4$ on the right of \eqref{bit} by $\prod_{i=1}^4f_1(x\chi_i)$. Taking $\chi_1=\chi_2=v$ and $\chi_3=\chi_4=v^{-1}$ marks $I-J=2I-u_j$. To count only the chosen square representatives, restrict the sum over $j$ in \eqref{bit} to $j\ge0$. These marks refer to the decoded lists. In particular $z$ on the right of \eqref{bit} records a signed vertex label. In the square family the factor $1+z^{-1}$ describes an identity in distribution. It does not specify the orientation of a particular orbit (see Corollary~\ref{cor:d} and the remark~following~it).

\subsection{Two exact complements}
We compare the palettes at fixed $h$. The two block parameters $k$ need not agree.

\begin{thm}\label{thm:inject}
By Theorem~\ref{thm:palette}, identify $\CalC_e(h)$ with the labels $(j,Q)$ satisfying $|Q|=h-j(j+e)$, with $j\in\Z$ for products and $j\ge0$ for squares. There are weight-preserving injections
\[
  \CalC_1(h)\ \hookrightarrow\ \CalC_0(h)\
      \hookrightarrow\ \CalC_1(h)\sqcup\CalC_1(h).
\]
The first misses exactly the labels with $j<0$ and those with $j\ge0$ for which $A$ has fewer than $j$ units. For $r\ge1$, let $L_r,M_r$ be the two copies of the set of square labels with $j=r-1$ in the second target. The second injection misses exactly the elements of $L_r$ for which $r$ occurs in neither $A$ nor $B$.
\end{thm}
\nextpage

\begin{proof}
The first injection keeps $j$ and appends $j$ units to $A$. The cost $j(j+e)$ of the label falls from $j(j+1)$ to $j^2$, preserving the total weight. Deleting the appended units inverts the map on precisely the stated image.

For the second injection, both $L_r$ and $M_r$ consist of quadruples of weight $h-r(r-1)$. Apply Table~\ref{tab:inject} and then encode the resulting square label.

\begin{center}
\begin{minipage}{.97\linewidth}
\captionof{table}{The injection into two copies. Here $r>0$, and $r\in A$ means that $r$ occurs in $A$ at least once. The entries $C$ and $D$ never change.}\label{tab:inject}
\centering
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllr@{}}
\toprule
Product label & Target & Operation & $\Delta |Q|$\\\midrule
$j=0$ & $M_1$ & keep $Q$ & $0$\\
$j=r$ & $L_r$ & add $r$ to $A$ & $r$\\
$j=-r$, $r\notin A$ & $L_r$ & add $r$ to $B$ & $r$\\
$j=-r$, $r\in A$ & $M_{r+1}$ & delete one $r$ from $A$ & $-r$\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

To invert in $L_r$, test first for $r$ in $A$. If present, delete one such part and take $j=r$. Otherwise, if $r$ occurs in $B$, delete it there and take $j=-r$. Failure of both tests gives exactly the announced complement. Every member of $M_1$ arises at $j=0$. In $M_{r+1}$ reinsert $r$ in $A$ and set $j=-r$. The label costs and the last column show that all inverse operations preserve $h$.
\end{proof}
\begin{cor}\label{cor:gaps}
We have
\begin{align}
 \mathcal R-\mathcal S
   &=\frac{1}{f_1^4}\sum_{r\ge1}x^{r^2}\bigl(1+(1-x^r)\bigr),\label{gap1}\\
 2\mathcal S-\mathcal R
   &=\frac{1}{f_1^4}\sum_{r\ge1}x^{r(r-1)}(1-x^r)^2.\label{gap2}
\end{align}
For every $h>0$,
\[
                       S(h)<R(h)<2S(h).
\]
\end{cor}
\begin{proof}
For $j=-r$, there is no restriction. For $j=r$, the condition that $A$ has at most $r-1$ units gives the factor $1-x^r$ relative to an unrestricted list. This proves \eqref{gap1}. Forbidding $r$ in each of two lists gives \eqref{gap2}. For $h>0$, the first complement contains the label $j=-1$ with $Q=(\vv,\vv,\vv,(1^{h-1}))$. The second contains the element of $L_1$ with $Q=(\vv,\vv,\vv,(h))$.
\end{proof}

The complements explain the positivity of the coefficients of positive degree despite the cancellation in \eqref{gap2}. Section~\ref{sec:random} compares their sizes.
\nextpage

{\linespread{1.055}\selectfont\setlength{\parskip}{2.65pt}\START
\renewcommand{\nextpage}{\par}
\section{A random maximiser}\label{sec:random}
Choose a vertex uniformly at random from $\M_n$ and denote its signed label by $J_h$. Compute $I_h=|A|+|B|$ for the vertex itself. For squares, this amounts to choosing an orbit uniformly and then choosing either member with probability $1/2$. For products, it amounts to choosing a colouring uniformly. Sampling product orbits uniformly need not give a uniform vertex, since self-conjugate vertices form orbits of size one.

\subsection{Two scales}
For each label $j$, write $u=u_j=h-j(j+e)$. Here $j$ is signed, even for squares. For all integers $j,i$,
\begin{equation}\label{exact}
 \pi_j=\PP(J_h=j)=\frac{p_4(u)}{B_e(h)},\qquad
 \pi_{j,i}=\PP(J_h=j,I_h=i)=\frac{p_2(i)p_2(u-i)}{B_e(h)}.
\end{equation}
This follows by splitting a quadruple into two pairs. Our convention for $p_r$ assigns zero mass to every infeasible index. For $h\ge1$ put
\[
 a=h^{1/4},\quad x=\frac{j+e/2}{a},\quad y=\frac{i-u/2}{a^3},\quad
 \gamma=\pi\sqrt{2/3},\; c=\sqrt{\gamma/\pi},\; f(x)=c\exp(-\gamma x^2).
\]
Let $X_h,Y_h$ denote these coordinates at the sampled vertex. In terms of $U,V$, they are, respectively, the profile difference divided by $2a$ and the weight difference $|U|-|V|-(T_\alpha-T_\beta)$ divided by $2a^3$. In particular, the centring $u/2$ in $Y_h$ depends on $j$.

\begin{thm}[Joint local law]\label{thm:joint}
For some $\eta>0$, uniformly over $(j,i)\in\Z^2$,
\begin{equation}\label{LL}
 |h \pi_{j,i}-f(x)f(y)|\ll a^{-2}\exp\bigl(-\eta(x^2+y^2)\bigr).
\end{equation}
In particular, as $h\to\infty$, $(X_h,Y_h)$ converges in distribution to a pair of independent centred normal variables $X,Y$ of variance $1/(2\gamma)$. For fixed nonnegative integers $r,t$,
\[
 \E X_h^rY_h^t=\E X^r\,\E Y^t+O_{r,t}(a^{-2}).
\]
For some $\eta'>0$ and all $z\ge0$,
\[
 \PP(\max(|X_h|,|Y_h|)>z)\ll\exp(-\eta'z^2).
\]
All estimates are uniform in the admissible $k,s$ and in $e$.
\end{thm}

The error in \eqref{LL} is absolute. On a fixed bounded set, division by the limiting density gives a relative error $O(h^{-1/2})$. No such relative bound holds on the whole lattice. The probabilities in Section~\ref{sec:components} require a second term in the marginal law of $J_h$. We derive it before proving Theorem~\ref{thm:joint}, using the same calculation to normalise both laws.
\nextpage

\clearpage\subsection{A cancellation in the first marginal}
Write $\mathcal B(v)=\exp(2\gamma\sqrt v)/(12v^{3/2})$ for $v>0$ and put $\sigma_e=e/4-1/6$.
\begin{prop}[Normalisation and marginal]\label{prop:marginal}
As $h\to\infty$,
\begin{align}
 B_e(h)&=\mathcal B(h)\left(1+\frac{\gamma\sigma_e-3/(2\gamma)}{a^2}
                      +O(a^{-4})\right),\label{asB}\\
 a \pi_j&= f(x)\left(1+\frac{P(x)}{a^2}\right)
              +O\bigl(a^{-4}\exp(-\eta x^2)\bigr),\label{corr}\\
 P(x)&=\frac74 x^2-\frac{\gamma}4x^4-\frac{11}{16\gamma}.\nonumber
\end{align}
The second estimate holds for every integer $j$, with some $\eta>0$ independent of the family.
\end{prop}
\begin{proof}
Appendix~\ref{app} proves, for $v=u-1/6$ tending to infinity,
\begin{equation}\label{p4}
 p_4(u)=\frac c{12}v^{-7/4}\exp(2\gamma\sqrt v)
 \left(1-\frac{35}{16\gamma\sqrt v}+O(v^{-1})\right).
\end{equation}
Here $v=h-a^2x^2+\sigma_e$. Set $W_j=a p_4(u)/\mathcal B(h)$. For $x^2\le\epsilon a^2$, with $\epsilon>0$ small and fixed, $v/h$ stays in $[1/2,2]$ for large $h$. Taylor expansion gives
\[
 \log\frac{W_j}{f(x)}=\frac{Q_e(x)}{a^2}
          +O\left(\frac{(1+x^2)^3}{a^4}\right),\quad\text{where}\quad
 Q_e(x)=\gamma\sigma_e+\frac74 x^2-\frac\gamma4x^4-\frac{35}{16\gamma}.
\]
Indeed, $2\gamma(\sqrt v-\sqrt h)$ contributes $-\gamma x^2+(\gamma\sigma_e-\gamma x^4/4)/a^2$ up to the stated error. The power contributes $7x^2/(4a^2)$ and the Bessel correction supplies the last constant. All derivatives used in the remainders are bounded on the indicated interval for $v/h$.

The full logarithm has absolute value at most $C(1+x^2)^2/a^2$, hence at most $C'+\gamma x^2/2$ after shrinking $\epsilon$. Apply $|\exp z-1-z|\le z^2\exp(|z|)/2$. Absorbing the resulting polynomial into a weaker Gaussian yields
\begin{equation}\label{raw}
 W_j=f(x)(1+a^{-2}Q_e(x))+O(a^{-4}\exp(-\eta x^2)).
\end{equation}
For $u\ge0$, the tangent bound $\sqrt u\le\sqrt h-x^2/2+e/(8\sqrt h)$ and the global estimate in Appendix~\ref{app} give $W_j\ll a^7\exp(-\gamma x^2)$. When $u<0$, we have $W_j=0$. For $x^2>\epsilon a^2$, the bound is $O(a^{-4}\exp(-\eta x^2))$ since $a^{11}\exp(-(\gamma-\eta)x^2)$ is bounded for $\eta<\gamma$. The main term in \eqref{raw} satisfies the same bound, proving \eqref{raw} throughout the tail.
\nextpage

\noindent To finish the normalisation, multiply \eqref{raw} by $1/a$ and sum over the grid $x=(j+e/2)/a$. Lemma~\ref{lem:grid} with $\delta=1/a$ and $l=4$ gives an error $O(a^{-4})$ for each polynomial times a Gaussian and a bounded sum for the Gaussian majorant. Since
\[
 \int_{\R} x^2 f(x)\dx x=\frac1{2\gamma},\qquad
 \int_{\R} x^4 f(x)\dx x=\frac3{4\gamma^2},
\]
we obtain $\int_{\R} f Q_e=\gamma\sigma_e-3/(2\gamma)$. This proves \eqref{asB}. Dividing $W_j$ by $B_e(h)/\mathcal B(h)$ to obtain $a\pi_j$ subtracts this integral from $Q_e$. The terms $\gamma\sigma_e$ cancel, giving \eqref{corr} with $P=Q_e-\int_{\R}fQ_e$ and the stated uniform remainder.
\end{proof}

In particular,
\[
 R(h)-S(h)\sim\tfrac12\mathcal B(h),\qquad
 2S(h)-R(h)\sim\frac{\gamma}{4\sqrt h}\mathcal B(h),\qquad
 \frac{R(h)}{S(h)}=2-\frac{\gamma}{2\sqrt h}+O(h^{-1}),
\]
since the coefficient of $a^{-2}$ in \eqref{asB} increases by $\gamma/4$ from $e=0$ to $e=1$.

\subsection{The joint estimate}
\begin{proof}[Proof of Theorem~\ref{thm:joint}]
Put $w=x^2+y^2$. At feasible points we have $0\le i,u-i\le h$ and
\[
 \sqrt i+\sqrt{u-i}\le\sqrt{2u}
                 -\frac{(i-u/2)^2}{4h^{3/2}}.
\]
Indeed, the second derivative of $\sqrt t$ is at most $-1/(4h^{3/2})$ on $(0,h]$. Apply Taylor's inequality at $u/2$ to the increments $\pm(i-u/2)$ and use continuity at zero. Together with the tangent bound for $\sqrt u$, \eqref{asB} and the global upper bound for $p_2$ in Appendix~\ref{app}, this gives
\begin{equation}\label{outer}
 h \pi_{j,i}\ll h^{5/2}\exp(-c_0 w),\qquad c_0=\gamma/(2\sqrt2).
\end{equation}
This bound includes the points of zero mass. In the region $w>\epsilon a^2$, the exponential absorbs any fixed power of $h$, so \eqref{LL} follows there.

In the complementary region $w\le\epsilon a^2$, take $\epsilon\le1/64$ and write
\[
 i=\frac h2(1+\zeta+\vartheta),\quad u-i=\frac h2(1+\zeta-\vartheta),\quad
 \zeta=-x^2/a^2+e/(4a^4),\quad \vartheta=2y/a.
\]
Since $|\vartheta|\le1/4$ and $\zeta\ge-1/64$, both arguments exceed $h/4$ for large $h$. In particular there are no infeasible points in this region. The asymptotic formula needed here is
\begin{equation}\label{p2}
 p_2(n)=\frac{1}{4\cdot3^{3/4}}n^{-5/4}
                \exp(\sqrt2\gamma\sqrt n)(1+O(n^{-1/2})).
\end{equation}
\nextpage
The sum of the two square roots in units of $\sqrt{h/2}$ is
\[
 \sqrt{1+\zeta+\vartheta}+\sqrt{1+\zeta-\vartheta}
 =2+\zeta-\frac{\vartheta^2}{4}+O(\zeta^2+|\zeta|\vartheta^2+\vartheta^4).
\]
Expand first in $\vartheta$ at zero, using evenness, and then in $\zeta$. All arguments lie in a fixed compact subinterval of $(0,\infty)$. Multiplication by $\gamma a^2$ gives the leading exponent $2\gamma\sqrt h-\gamma w$ with an error $O((1+w)^2/a^2)$. The product of powers contributes a factor $((1+\zeta)^2-\vartheta^2)^{-5/4}$, whose logarithm is $O((1+w)/a^2)$. The remaining constant after multiplication by $h$ and division by $\mathcal B(h)$ is
\[
        \frac{12\cdot 2^{5/2}}{16\cdot 3^{3/2}}=\frac{\gamma}{\pi}=c^2.
\]
Thus $|\log(h \pi_{j,i}/(f(x)f(y)))|\le C(1+w)^2/a^2$. Shrinking $\epsilon$ bounds this by $C'+\gamma w/2$. The inequality $|\exp \xi-1|\le |\xi|\exp(|\xi|)$ now proves \eqref{LL} with a smaller Gaussian exponent.

The meshes are $1/a$ and $1/a^3$, so each lattice cell has area $1/h$. On fixed rectangles the Riemann sums converge uniformly in the shifts of the inner grid. Factoring out $\exp(-\eta' z^2)$ on $w>z^2$ and summing the remaining Gaussian gives the tail bound and, together with \eqref{LL}, convergence in distribution. For fixed $r,t$, the error in the mixed moment is bounded by a constant times
\[
 a^{-2}\frac1a\sum_j |x|^r \exp(-\eta x^2)
 \left(\frac1{a^3}\sum_i |y|^t \exp(-\eta y^2)\right)=O_{r,t}(a^{-2}).
\]
Lemma~\ref{lem:grid} bounds the inner grid sum uniformly in the shift $-u_j/2$, and then the outer sum. For the main term, apply the lemma first with $l=2$ to $y^tf(y)$. The uniform $O_t(a^{-6})$ error is summed against $|x|^rf(x)$ with mesh $1/a$. The outer step for $x^rf(x)$ contributes~$O_r(a^{-2})$.
\end{proof}

\clearpage\subsection{Orientation and the colour statistic}
The two labels of a square orbit are $j_+=\max(d,-1-d)$ and $-1-j_+$. Changing orientation replaces $I_h$ by $u-I_h$ and $j$ by $-1-j$, negating both coordinates. The representative has coordinates $(|X_h|,\operatorname{sgn}(X_h)Y_h)$. Since $\PP(X=0)=0$ and $Y$ is independent and symmetric, the limit has law $(|X|,Y)$. The local masses of the representative for $j\ge0$ are twice those in \eqref{exact}.

\begin{cor}\label{cor:d}
For a uniformly random colouring in either palette, $d/a$ converges in law to $X$. For each fixed integer $r\ge0$, $\E[(d/a)^r]=\E X^r+O_r(a^{-2})$.
\end{cor}
\begin{proof}
For products, $d=J_h$. For squares, take the coefficient of $x^h$ in \eqref{bit} and divide by $2S(h)$. This gives
\[
 J_h\ \stackrel{\rm law}{=}\ d-B_*,\qquad
 \text{where $B_*$ is a fair bit independent of $d$.}
\]
Hence $X_h$ has the law of $d/a+(1/2-B_*)/a$. The correction is bounded by $1/(2a)$, so weak convergence follows. For $r\ge1$, the linear term in the binomial expansion has mean zero by independence. Every other correction has a factor $a^{-l}$ with $l\ge2$ and a lower moment of $d/a$. Induction from the zeroth moment, using Theorem~\ref{thm:joint}, proves the rate.
\end{proof}
The identity $J_h\stackrel{\rm law}{=}d-B_*$ concerns distributions over the whole square palette. For example, when $d=-2$, the actual orbit labels are $1,-2$, whereas $d-B_*$ takes values $-2,-3$ conditional on this $d$. Hence the independent bit cannot be used to orient~that~orbit.
\nextpage

\section{Components and the last position in a block}\label{sec:components}
\markboth{5.4\quad Orientation \enspace / \enspace 6\quad Components}{}
In the graph $H(q)$ we now keep track of $k$ as well as $e,h$. Let $Y_4(u)$ denote the graph on ordered quadruples of partitions of total weight $u$, with two quadruples adjacent when their total distance $\D$ is two. Call an edge of $H(q)$ \emph{ordinary} if the endpoints have the same $j$ and are adjacent as quadruples. Write
\[
  \epsilon_{\rm end}=\one_{\{k=h+e\}},\qquad
  \mathcal J_0=\{-1,0,1\},\qquad \mathcal J_1=\{-1,0\}.
\]
Thus $\epsilon_{\rm end}=1$ exactly at the last position in a block. In the product family, $h=0$ always gives $\epsilon_{\rm end}=0$.

\subsection{Which profile classes merge?}
\begin{prop}[Eriksson and ZMD Math Lab {\cite{erik,zmd}}]\label{prop:geom}
The graph formed by the ordinary edges is the disjoint union of the connected graphs $Y_4(u_j)$, one for each $j$ with $u_j\ge0$. If $\epsilon_{\rm end}=0$, this is the whole induced graph. If $\epsilon_{\rm end}=1$, obtain the full graph by the following rule. For each ordered pair below, form the set of pairs obtained by deleting one corner cell. Add exactly the missing edges of the clique on each such set.
\[
 \begin{array}{ll}
 e=0:&(\delta_{k+1},\delta_k),\ (\delta_k,\delta_{k+1}),\\
 e=1:&(\delta_k,\delta_k).
 \end{array}
\]
Exactly the profile classes indexed by $\mathcal J_e$ then merge into one component.
\end{prop}
\clearpage\markboth{6\quad Components and the last position in a block}{}
\begin{proof}
We follow \cite[\S2 for labels, \S\S3--4 for unions and cliques]{zmd}. Within a fixed profile the maps $(A,B)\mapsto U$ and $(C,D)\mapsto V$ in \eqref{double} cannot increase distance. Indeed, compare right additions with right additions and lower with lower as in \eqref{iso}. Cross-intersections can only reduce the distance. Since distinct images of equal size are at distance at least two, every ordinary move gives an edge. For connectivity (cf.~\cite[Theorem~1.1(iv)]{erik}), view a quadruple as a finite order ideal in four disjoint copies of the coordinatewise ordered positive quadrant. To move towards a target quadruple, remove a maximal cell absent from the target and add a minimal cell of the target missing from the current quadruple. All predecessors of the added cell belong to both ideals, and no cell of the target lies above the removed cell. This preserves the ideal property and reduces the distance by two. Thus $Y_4(u)$ is connected, including its singleton at $u=0$.

Consider a nonordinary edge and take the union of its endpoints separately on each side of the pair. By \eqref{iso}, the union has weight $q+1$. If the profiles differ, the cell must pass from one side to the other. Otherwise one side would keep its count and the fixed sum would force the other to do so too. Suppose the cell leaves the second side. That side cannot gain a distinct size, since $T_\beta+u_j<T_{\beta+1}$ by Proposition~\ref{prop:profiles}. Each count changes by at most one. Hence the first side goes from $\alpha$ to $\alpha+1$ sizes. Its final weight is at least $T_{\alpha+1}$ and at most $T_\alpha+u_j+1\le T_{\alpha+1}$.
\nextpage
Equality forces the enlarged side to be $\delta_{\alpha+1}$ and the original second side to be $\delta_\beta$. These are the two parts of the union.

Now suppose the profile is unchanged. The distance comparison would be exact in the absence of cross-intersections, making the edge ordinary. So on one side of the pair, with $r\in\{\alpha,\beta\}$ distinct sizes, a right addition at one endpoint meets a lower addition at the other, say in cell $(i,l)$. Then $i+l\ge r+2$. On the first diagonal outside $\delta_r$, number the cells from top to bottom by $1,\ldots,r+1$. Since row and column lengths decrease weakly, the right addition covers positions $1$ to $i$, and the lower addition covers positions $r+2-l$ to $r+1$. Thus on this side the union contains $\delta_{r+1}$. At most $T_r+u_j+1\le T_{r+1}$ cells are available, forcing $\delta_{r+1}$ on this side and $\delta_{\rho(q)-r}$ on the other.

In both cases $q+1\ge w(\rho(q)+1)>q$. Thus $q+1=w(\rho(q)+1)$, forcing the displayed pairs. Since $w(\rho(q)+1)-q=k+1-e-h$, this is the last position $k=h+e$. Conversely, deleting any corner of one of these pairs decreases the total distinct-size count by one. Any two different deletions are adjacent. Deleting on the first or second side gives labels $-1$ and $0$, respectively, for squares. For products, the displayed pairs give $0,1$ and $-1,0$, respectively. This proves the merger, which also follows from \cite[Remark~1.2]{erik}.
\end{proof}
\par\vspace{5pt}\noindent\begin{minipage}{\linewidth}\centering\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\tikzset{inside/.style={circle,minimum size=6.7mm,inner sep=.2mm,draw=teal,fill=white,line width=.9pt},
outside/.style={rectangle,inner xsep=2.2pt,inner ysep=3pt,draw=ink,fill=fog,rounded corners=1.2pt},
extra/.style={draw=ochre,line width=1.1pt,dashed}}
\foreach \x/\q/\words in {0/3/{last position},7.8/7/{not the last position}}{
\begin{scope}[shift={(\x,0)}]
\node[ink] at (0,1.98){$q=\q$\quad{\sffamily\small\words}};
\foreach \i/\a/\b in {A/-.92/.94,B/-.92/-.94,C/.92/.94,D/.92/-.94}{\node[inside](\i) at (\a,\b){$\i$};}
\node[outside](L) at (-2.72,0){$j=1$};
\node[outside](R) at (2.72,0){$j=-1$};
\draw[ink,line width=.78pt] (A)--(B)--(D)--(C)--(A)--(D) (B)--(C);
\ifnum\q=3
\draw[extra] (A)--(L)--(B) (C)--(R)--(D);
\node at (0,-1.79){\textsf{10 edges, one component}};
\else
\node at (0,-1.79){\textsf{6 edges, three components}};
\fi
\end{scope}}
\draw[grid] (3.9,-1.89)--(3.9,1.99);
\end{tikzpicture}
\par\captionof{figure}{The six product vertices at $h=1$ for $q=3$ (left, last position in the block) and $q=7$ (right). Each letter names the only nonempty list in a quadruple with $j=0$. The outer vertices $j=\pm1$ have empty quadruples. At $q=3$, four extra edges (dashed) join them to the central clique. Crossings are not vertices.}\label{fig:graphs}\end{minipage}\par\vspace{4pt}

\noindent When the corner in row $i$ of $\delta_l$ is deleted, the two residual lists on that side are the one-row partitions $(i-1)$ and $(l-i)$, with $(0)=\vv$. Indeed, the first outside diagonal of $\delta_{l-1}$ has a single gap, at $i$. The other two lists are empty. To test adjacency after decoding the colours, first check for an ordinary edge. If $\epsilon_{\rm end}=1$, also check whether both vertices arise by deletion from the same displayed pair. For squares, orient both vertices before either test. At $h=0$, the product graph has one vertex and the square graph has two, adjacent exactly when $k=1$.

The same description recovers the edge increments in \cite{erik,jury,zmd}. For a union $(\delta_l,\delta_t)$, deletions on the same side in rows $i$ and $i'$ give pairs at distance two when $i\ne i'$. Their residual quadruples are at distance $2|i-i'|$, so the ordinary edges form a path in row order. Opposite sides have different profiles. Thus each clique adds $\binom{l+t}2-(l-1)-(t-1)$ edges. Distinct unions cannot contribute the same edge, since the endpoints of an edge determine their union. This gives $2h^2+h+1$ new edges for squares and $4h^2-2h+2$ for products at the last position.
\nextpage

\subsection{How much can an ordinary move change?}
A small change in the diagram can alter many multiplicities in the colouring. For colourings $Z,Z'$ we use the distance
\[
                 \|Z-Z'\|_1=\sum_{\ell,t}|m_t(Z_\ell)-m_t(Z'_\ell)|.
\]
For a square vertex use the colouring of its orbit. On an ordinary edge both vertices have the same orientation relative to the chosen representative.

\begin{prop}\label{prop:cost}
For either palette, the maximum of this distance over ordinary edges is $\Theta(\sqrt h)$ as $h\to\infty$, uniformly in the admissible $k,s$. This also holds for $\widetilde\Phi$.
\end{prop}
\begin{proof}
Within a fixed signed layer, choosing the square representative or conjugating a negative product label changes both endpoints in the same way. Their quadruples still differ by one move. At most four parts, counted with multiplicity, disappear or appear. Their contributions to $A_0,B_0,C_0,D$ and to the paired copies in $X_*,Y_*$ change by $O(1)$ in total. The sets $X_0,Y_0$ each consist of distinct positive integers with sum at most $h$, so each has at most $\sqrt{2h}$. This proves the upper bound even when the exchange of sets occurs at only one endpoint.

For the lower bound, take $j=0$ and the largest $r\ge1$ with $h_0=3r^2+5r+1\le h$. Put $P=(2r,2r-1,\ldots,r+1)$. Let $A$ consist of a first part $4r+1$ followed by the doubled parts of $P$. Set $B=C=\vv$ and put $h-h_0$ units in $D$. Move the final cell of the first row of $A$ to a new row of length $1$ in $D$. This adds a second copy of the first row of $P$, of length $2r$. The move is ordinary and $r\asymp\sqrt h$.

By Lemma~\ref{lem:position} the nonnegative occupied positions change from
\[
     \{2r-1,2r-3,\ldots,1\}
     \quad\text{to}\quad
     \{2r-1\}\cup\{2r-2,2r-4,\ldots,0\}.
\]
Only $2r-1$ belongs to both sets, so their symmetric difference has size $2r-1$. The negative vacant positions change from $-1,\ldots,-r$ to $-1,\ldots,-r-1$. In the square case the vacancy at $-1$ triggers the same exchange at both endpoints. The new vacancy contributes one change. Since $B=C=\vv$, no paired copies can cancel a change. The loss of $4r+1$ from $A_0$ and the new unit in $D$ add two more changes, giving distance exactly $2r+2$. On this layer $\widetilde\Phi$ coincides with $\Phi$.
\end{proof}

This lower bound concerns only the maps constructed here and the multiplicity distance. It leaves open whether another encoding admits a uniformly bounded number of changes on ordinary edges. It also gives no running-time lower bound for recognising adjacency.
\nextpage

\subsection{The size seen from a vertex}
At fixed $n$, put $\mathcal J=\mathcal J_e$. The colouring determines $|K|$ directly.
\begin{equation}\label{size}
 |K|=\begin{cases}
 \displaystyle\sum_{j\in\mathcal J}p_4(u_j)&
           \epsilon_{\rm end}=1,\ d\in\mathcal J,\\[4pt]
 p_4(h-d(d+e))&\text{otherwise}.
 \end{cases}
\end{equation}
For products, $j=d$. For squares, the two actual labels are $d,-1-d$ in some order. They have the same value of $u_j$, and $\mathcal J_1$ is invariant under their interchange. Equation~\eqref{size} therefore needs no orientation bit, even though deciding whether two vertices lie in the same component may require one.

\begin{thm}\label{thm:size}
Let $K$ be the connected component containing a uniformly random vertex. Uniformly in the admissible $k,s$ and in $e$, as $h\to\infty$,
\[
   Z_h=\frac{a|K|}{B_e(h)}\ \Longrightarrow\ f(X),\qquad
   \E Z_h^\theta\longrightarrow\frac{c^\theta}{\sqrt{1+\theta}}\quad(\theta>0),
\]
where $X$ has density $f$. In particular the limiting variable is supported on $[0,c]$.
\end{thm}

\begin{proof}
Outside the classes that merge ($j\in\mathcal J_e$ when $\epsilon_{\rm end}=1$), \eqref{corr} gives $Z_h=f(X_h)+O(a^{-2})$ uniformly, since a polynomial times a Gaussian is bounded. This exceptional set has probability $O(a^{-1})$ and $Z_h$ is uniformly bounded there too, as at most three terms $a \pi_j$ are added. Theorem~\ref{thm:joint} gives the distributional limit. Boundedness gives convergence of positive moments, with $\int f^{1+\theta}=c^\theta/\sqrt{1+\theta}$ by Gaussian integration.
\end{proof}

\clearpage
Choosing a vertex uniformly thus samples components in proportion to their sizes. If we choose $m$ vertices independently and uniformly with replacement, conditioning on the first gives the exact identity
\begin{equation}\label{cond}
 \PP(\text{all $m$ vertices lie in the same component})=\E\left[\left(\frac{|K|}{B_e(h)}\right)^{m-1}\right].
\end{equation}
For $m=2$, Figure~\ref{fig:graphs} gives probability $1$ at $q=3$ and $(1^2+4^2+1^2)/6^2=1/2$ at $q=7$. Although the exceptional probability in the proof tends to zero, the merger produces the largest correction to the leading term of this probability in Theorem~\ref{thm:collision}.

\nextpage

\subsection{Three terms for independent choices}
\begin{thm}\label{thm:collision}
For a fixed integer $m\ge2$, write $\Pi_m$ for the probability in \eqref{cond}. Set $b=|\mathcal J_e|=3-e$ and
\[
 A_m=\frac{c^{m-1}}{\sqrt m},\quad
 B_m=(b^m-b)c^m,\quad
 C_m=\frac{A_m}{16\gamma}\left(-11m+14-\frac3m\right).
\]
Then, uniformly in $k,s$ and $e$,
\begin{equation}\label{three}
 \Pi_m=\frac{A_m}{a^{m-1}}+\epsilon_{\rm end}\frac{B_m}{a^m}
       +\frac{C_m}{a^{m+1}}+O_m(a^{-m-2}).
\end{equation}
When $\epsilon_{\rm end}=0$, the remainder improves to $O_m(a^{-m-3})$.
\end{thm}
\begin{proof}
Set $\Pi_m^\circ=\sum_{j\in\Z}\pi_j^m$, the value $\Pi_m$ would have without the merger. By Proposition~\ref{prop:geom},
\begin{equation}\label{merge}
 \Pi_m=\Pi_m^\circ+\epsilon_{\rm end}
 \left\{\left(\sum_{j\in\mathcal J_e}\pi_j\right)^m-
                       \sum_{j\in\mathcal J_e}\pi_j^m\right\}.
\end{equation}
By \eqref{corr}, uniformly in $j$, with some $\eta_m>0$,
\[
 (a \pi_j)^m=f(x)^m\{1+m a^{-2}P(x)\}
               +O_m(a^{-4}\exp(-\eta_m x^2)).
\]
Indeed, every term omitted contains either one remainder or two corrections. All polynomial factors are absorbed by decreasing the Gaussian exponent. The grid in $x$ is shifted by $e/(2a)$. Applying Lemma~\ref{lem:grid} with $l=4$ gives
\[
 a^{m-1}\Pi_m^\circ
  =\int_{\R}f(x)^m\dx x+
      \frac m{a^2}\int_{\R}f(x)^m P(x)\dx x+O_m(a^{-4}).
\]
The first integral is $A_m$. Under the density $f(x)^m/A_m$, the second and fourth moments are $1/(2m\gamma)$ and $3/(4m^2\gamma^2)$. Thus the second coefficient is
\[
 m A_m\left(\frac{7}{8m\gamma}-\frac{3}{16m^2\gamma}
                         -\frac{11}{16\gamma}\right)=C_m.
\]
For each merging index $j$, we have $x=O(a^{-1})$. Since $f'(0)=0$, \eqref{corr} gives $\pi_j=c/a+O(a^{-3})$. The braces in \eqref{merge} therefore contribute $B_m a^{-m}+O_m(a^{-m-2})$. In particular they have no term at order $a^{-m-1}$. These estimates prove both assertions.
\end{proof}
\clearpage
\lead{Two choices}
For $m=2$, let $\Pi_2^{\rm end}$ denote the probability at the last position and $\Pi_2^\circ$ its value elsewhere. Equation~\eqref{three} gives
\begin{align}
 \Pi_2^\circ&=\frac{c}{\sqrt2\,a}
             -\frac{19c}{32\sqrt2\,\gamma a^3}+O(a^{-5}),\label{two1}\\
 \Pi_2^{\rm end}&=\frac{c}{\sqrt2\,a}
             +\frac{b(b-1)c^2}{a^2}
             -\frac{19c}{32\sqrt2\,\gamma a^3}+O(a^{-4}).\label{two2}
\end{align}
For $h\ge1$, compare the last position $k=h+e$ with any $k\ge h+e+1$. At fixed $h$ and $e$ the masses $\pi_j$ are the same in both cases. The increment $\Pi_2^{\rm end}-\Pi_2^\circ$ is exactly $2\pi_0^2$ for squares, since $\pi_{-1}=\pi_0$, and $4\pi_0\pi_1+2\pi_1^2$ for products, since $\pi_{-1}=\pi_1$. Thus the leading increments differ by a factor of three.

We estimate the two coefficients separately using the statistics
\[
 \widehat B_2=a^2(\Pi_2^{\rm end}-\Pi_2^\circ),\qquad
 \widehat C_2=a^2(a\Pi_2^\circ-A_2).
\]
Each differs from its limit by $O(a^{-2})$. To see why extracting $C_2$ directly from \eqref{two2} is less accurate, put $\lambda_j=-11/(16\gamma)-\gamma(j+e/2)^2$. For the finitely many merging labels, \eqref{corr}~gives
\[
  \pi_j=\frac ca\left(1+\frac{\lambda_j}{a^2}+O(a^{-4})\right).
\]
Inserting this into the increment above gives
\[
 a^3\left(\Pi_2^{\rm end}-\frac{A_2}{a}-\frac{B_2}{a^2}\right)-C_2
   = \frac{2(b-1)c^2}{a}\sum_{j\in\mathcal J_e}\lambda_j+O(a^{-2}).
\]
Every $\lambda_j$ is negative, so the error really is of order $a^{-1}$. Table~\ref{tab:prob} is computed from exact integer sums of $p_4(u_j)$ and $p_4(u_j)^2$ and the exact increments above. Values are rounded only for display.

\begin{center}
\begin{minipage}{.97\linewidth}
\captionof{table}{The statistics $\widehat B_2$ and $\widehat C_2$ separate the effect of the last position from the common correction. The last row gives their limits $B_2$ and $C_2$ in \eqref{three}.}\label{tab:prob}
\centering
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}
\toprule
&\multicolumn{2}{c}{$\widehat B_2$}&\multicolumn{2}{c}{$\widehat C_2$}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
$h$ & Product & Square & Product & Square\\\midrule
$100$ & $3.392880$ & $1.371856$ & $-0.144991$ & $-0.148710$\\
$2\,000$ & $4.491019$ & $1.568529$ & $-0.147224$ & $-0.148103$\\
$50\,000$ & $4.813363$ & $1.619791$ & $-0.147762$ & $-0.147940$\\
$65\,536$ & $4.824081$ & $1.621453$ & $-0.147779$ & $-0.147935$\\\midrule
Limit & $4.898979$ & $1.632993$ & $-0.147898$ & $-0.147898$\\\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

The factor $b^m-b$ counts ordered $m$-tuples of merging classes whose entries are not all equal. The common term $C_m$ comes from the normalised profile masses alone. Neither calculation uses edge counts.
\nextpage
\par\clearpage}
\section{Averages over offsets and integers}\label{sec:averages}
As $n$ grows, the position $h$ returns to zero infinitely often, so the large-$h$ estimates do not give a pointwise asymptotic formula in $n$. Define $M(n)=|\M_n|$, so that $M(T_s+q)=F(q)$ and $F(0)=1$. All logarithms are natural.

\subsection{Envelopes and sums}
For $q>0$, the uniform estimate from \eqref{asB} is
\begin{equation}\label{logF}
              \log F(q)=2\gamma\sqrt h+O(\log(h+2)).
\end{equation}
For $h\ge1$, the error term in \eqref{logF} equals $-\tfrac32\log h-\log 12+O(h^{-1/2})$. Its effect on the variable in \eqref{cdfq} can be of order $(\log Q)/Q^{1/4}$. We have $h\le\sqrt q$, $q\le s\le\sqrt{2n}$. The last product positions $q=k(k+2)$ give $h=k$, and taking $s=q$ there makes both inequalities asymptotically sharp at the appropriate scales. At the first position of each product block ($h=0$) we have $F(q)=1$, as at $q=0$ for every staircase. Thus
\begin{equation}\label{envelope}
 \limsup_{q\to\infty}\frac{\log F(q)}{2\gamma q^{1/4}}=
 \limsup_{n\to\infty}\frac{\log M(n)}{2\gamma(2n)^{1/8}}=1,
\end{equation}
while both lower limits are zero.

\begin{thm}\label{thm:means}
Let $Q,N$ be positive integers, $K=\sqrt Q$ and $s_N=\lfloor(\sqrt{8N+1}-1)/2\rfloor$. With $\mathcal B$ as in \eqref{asB},
\begin{align}
 \sum_{0\le q\le Q}F(q)&=\frac{2K}{\gamma^2}\mathcal B(K)
                  \left(1+O(K^{-1/2})\right),\label{sumq}\\
 \sum_{1\le n\le N}M(n)&=\frac{4s_N^{5/4}}{\gamma^3}\mathcal B(\sqrt{s_N})
                  \left(1+O(s_N^{-1/4})\right).\label{sumn}
\end{align}
\end{thm}
\begin{proof}
For fixed $0<\alpha<1$, $b>0$ and real $d$, integral comparison gives
\[
 \sum_{1\le v\le H}v^d\exp(bv^\alpha)
  =\frac{H^{d+1-\alpha}\exp(bH^\alpha)}{b\alpha}
    \left(1+O(H^{-\alpha}+H^{\alpha-1})\right).
\]
Indeed, the summand eventually increases, so the error of comparison is at most the final summand plus a constant. In the integral, substitute $z=v^\alpha$ and integrate by parts once. Splitting at $H^\alpha/2$ shows that the remaining integral is $O(H^{-\alpha})$ relative to the leading term. Applying the same estimate with $d-\xi$ in place of $d$ shows that a relative error $O(v^{-\xi})$, $\xi>0$, contributes a relative $O(H^{-\xi})$.

By \eqref{asB}, each block with parameter $k$ contributes $\sqrt{k}\,\mathcal B(k)/\gamma$ with relative error $O(k^{-1/2})$. In the square block we sum $2S(h)$. Ending at $h=k-1$ changes the sum by one term of this same relative order. Summing both contributions over $k$ with $\alpha=1/2$ gives \eqref{sumq}. The final incomplete pair of blocks contributes $O(\sqrt K\,\mathcal B(K))$, which also covers replacing $K$ by its integer part.
\nextpage
For a complete staircase interval $T_s\le n<T_{s+1}$, use \eqref{sumq} with $Q=s$. Its main term is $2\sqrt s\,\mathcal B(\sqrt s)/\gamma^2$. The new exponent has $\alpha=1/4$, so summation over $s$ introduces the factor $2s_N^{3/4}/\gamma$. The inherited error and the error of integral comparison are both $O(s_N^{-1/4})$ in relative terms. The final incomplete staircase interval contributes a relative error $O(s_N^{-3/4})$. This proves \eqref{sumn}.
\end{proof}

\subsection{Logarithms at a uniform index}
The normalising denominators below depend on the upper end $Q$ or $N$ of the sampling range, unlike the pointwise normalisation in \eqref{envelope}.

\begin{thm}\label{thm:cdf}
Let $q$ be uniform on $\{1,\ldots,Q\}$ and $n$ uniform on $\{1,\ldots,N\}$. Then for $0\le t\le1$,
\begin{align}
 \PP\left(\frac{\log F(q)}{2\gamma Q^{1/4}}\le t\right)&\longrightarrow 2t^2-t^4\qquad(Q\to\infty),\label{cdfq}\\
 \PP\left(\frac{\log M(n)}{2\gamma(2N)^{1/8}}\le t\right)
 &\longrightarrow \frac83t^2-2t^4+\frac13t^8\quad(N\to\infty).\label{cdfn}
\end{align}
The limiting distribution functions are zero for $t<0$ and one for $t>1$.
\end{thm}
\begin{proof}
Let $U,V,W$ be independent random variables, uniform on $[0,1]$. For uniform $q$,
\[
                 (q/Q,h/\sqrt q)\ \Longrightarrow\ (U,V).
\]
In each complete block the first coordinate varies by $O(Q^{-1/2})$. The second differs from a regular grid on $[0,1]$ by $O(1/k)$ since $\sqrt q=k+O(1)$. For a continuous test function, fix the first coordinate and approximate the integral over the second by a Riemann sum. The error is uniform after discarding $k$ below a fixed large cutoff. Those initial blocks have vanishing total proportion, as does the final incomplete block. Integrating over the first coordinate gives the product law.

In a complete staircase interval the offsets are uniform on $\{0,\ldots,s\}$. Excluding $q=0$ discards a proportion $1/(s+1)$. Conditional on $s$, the same argument applies to $(q/s,h/\sqrt q)$, with the convergence uniform for all sufficiently large $s$. We may set both coordinates to zero at $q=0$. Moreover $s^2/(2N)$ differs from $n/N$ by $O(N^{-1/2})$. The final incomplete interval has negligible probability. Thus the joint limit with $s^2/(2N)$ as third coordinate is $(U,V,W)$. Indeed, for a product of a continuous test function of the first two coordinates and one of the third, the conditional error is below any prescribed tolerance once $s$ exceeds a corresponding cutoff. The finitely many smaller intervals have vanishing total probability. By the Stone--Weierstrass theorem, finite sums of such products are uniformly dense in the space of continuous functions on the cube.

By \eqref{logF}, the two normalised logarithms converge in distribution to $U^{1/4}V^{1/2}$ and $W^{1/8}U^{1/4}V^{1/2}$, respectively. The first distribution function is $\int_0^1\min(1,t^2 u^{-1/2})\dx u=2t^2-t^4=:\Psi(t)$. For the second, integrate $\Psi(\min(1,tw^{-1/8}))$ over $0<w<1$. Splitting at $w=t^8$ gives \eqref{cdfn}.
\end{proof}
\nextpage

{\linespread{1.005}\selectfont\setlength{\parskip}{2.4pt}\START
\section{Conclusion}\label{endsec}
The two distinguished colours serve two purposes. The difference $d$ between the counts of sizes of odd multiplicity determines the profile up to orientation for squares. Pairs of equal parts store part of the residual quadruple. At fixed $n$, the profile and the rule for the last position in a block suffice to determine component size. Deciding adjacency also requires the residual data. The merging classes have vanishing total probability. Their merger preserves the limiting size law but changes the second term in the probability of sharing a component.

In Theorem~\ref{thm:size}, components are sampled in proportion to their sizes. If we choose a component uniformly among all components, the same scaling gives a limit of zero in probability. Indeed, by \eqref{profile} there are $2\sqrt h+O(1)$ feasible labels and merging removes at most two components. The mean of the scaled size is therefore $a/(2\sqrt h+O(1))=o(1)$, and Markov's inequality applies.

On the central product layer, conjugation has a direct rule via Frobenius coordinates (Section~\ref{sec:conj}). One question remains open. Can we recover the profile from two colours while keeping the multiplicity distance bounded on all ordinary edges? Proposition~\ref{prop:cost} concerns only the encodings constructed here.

\appendix
\section{Coefficient and grid estimates}\label{app}\markboth{8\quad Conclusion \enspace / \enspace A\quad Coefficient estimates}{}
\subsection{The two partition estimates}
The sequences $p_2$ and $p_4$ are \oeis{000712} and \oeis{023003}, respectively \cite{oeis}.
For completeness we derive the input to Section~\ref{sec:random} from Sussman \cite[Theorem~1.1, equations (11)--(16)]{su}. For $\eta(\tau)^{-r}$ with $r=2,4$, his only nonzero exponent is $\delta_1=-r$. Put
\[
  A_r^*=\frac{r\pi^2}6,\quad v=n-r/24,\quad
  z=2\sqrt{A_r^* v},\qquad \nu=1+r/2.
\]
For $n\ge1$ we have $v>0$. Sussman's constants are $c_1=r/2$, $c_2(l)=1$, $c_3(l)=r$ for every $l$. His hypotheses $c_1>0$ and $g(l)\ge0$ hold since $g(l)=1-r/24$ and $r=2,4$. His~theorem~gives
\[
 p_r(n)=2\pi\left(\frac r{24v}\right)^{\nu/2}
             \sum_{l\ge1}\frac{K_l(n)}l I_\nu(z/l),
\]
where $I_\nu$ is the modified Bessel function of the first kind and $K_l$ is the sum in his equation (14). The summands of $K_l$ have modulus one, so $|K_l|\le l$ and $K_1=1$ (the sole residue is zero and the Dedekind sum is empty). The positive series for $I_\nu(t)$ gives $I_\nu(t)\ll_\nu t^\nu\exp(t)$ for $t>0$. Indeed, $\nu$ is an integer here, so $(j+\nu)!\ge j!$. Together with $\binom{2j}{j}\le4^j$, this bounds the remaining series by a constant times $\cosh t$. Thus the terms $l\ge2$ in the sum contribute $O_\nu(z^\nu\exp(z/2))$ since $\nu>1$.

The fixed-order expansion \cite[10.40.1, 10.17.1]{dlmf} now gives
\begin{equation}\label{bessel}
 p_r(n)=
 \frac{(A_r^*)^{(r+1)/4}}{2\sqrt\pi(2\pi)^{r/2}}\,
 v^{-(r+3)/4}\exp(z)
 \left(1-\frac{4\nu^2-1}{8z}+O_r(z^{-2})\right).
\end{equation}
For $r=4$, the constant $(2/3)^{5/4}/8=c/12$ and $z=2\gamma\sqrt v$ give \eqref{p4}. For $r=2$, replacing $v$ by $n$ incurs a relative error $O(n^{-1/2})$ and gives~\eqref{p2}.
\nextpage
Enlarging the implied constant to cover finitely many small $n$, including $p_r(0)=1$, gives the following global bound for both values of $r$ and every integer $n\ge0$,
\[
            p_r(n)\ll_r(1+n)^{-(r+3)/4}\exp(2\sqrt{A_r^*n}).
\]
Using this argument for $p_4$ and summing \eqref{raw} avoids a separate expansion for each of the two products in \eqref{prod}.

\subsection{Shifted grids}
\begin{lemma}\label{lem:grid}
Let $g$ be a polynomial times $\exp(-\eta x^2)$ with $\eta>0$. For $0<\delta\le1$, any real shift $\xi$, and any integer $l\ge2$,
\[
 \delta\sum_{j\in\Z}g(\delta(j+\xi))
                 =\int_{\R}g(t)\dx t+O_{g,l}(\delta^l).
\]
Moreover, with $|g|$ in place of $g$, the grid sums multiplied by the mesh are bounded uniformly in the shift and the mesh.
\end{lemma}
\begin{proof}
With the Fourier transform $\widehat g(\omega)=\int_{\R}g(t)\exp(-2\pi i\omega t)\dx t$, Poisson summation for Schwartz functions gives the difference as
\[
 \sum_{n\ne0}\exp(2\pi i n\xi)\widehat g(n/\delta).
\]
Equivalently, expand the periodised function on the left in a Fourier series in $\xi$. Integrating over one period and changing variables gives precisely these coefficients, with the integral as the constant term. Integration by parts $l$ times bounds the absolute sum of the nonconstant terms by
$2\zeta(l)\|g^{(l)}\|_1(\delta/(2\pi))^l$. Finally, $|g|$ is bounded by a constant times $\exp(-\eta x^2/2)$, to which the first part applies.
\end{proof}
For the joint lattice the inner shift is $-u_j/2$ and hence can depend on the outer index $j$. Taking the inner sum with its actual shift and using the uniform bound before the outer sum is what permits the two successive applications in the proof of Theorem~\ref{thm:joint}.

\section*{Computations and use of AI}
\markboth{Computations and use of AI}{}
Computer checks covered the colour maps, the graph examples, both injections and the asymptotic estimates. Table~\ref{tab:prob} was computed using a recurrence for $p_4$ based on triangular numbers from Jacobi's identity for $f_1^3$. It was independently checked using Euler's pentagonal recurrence. The proofs do not depend on these calculations.

ChatGPT (OpenAI) contributed substantially to the development and checking of proofs, the design and execution of computations, literature searches, drafting, editing and mathematical review. Claude (Anthropic), Gemini (Google) and DeepSeek provided additional mathematical feedback. Claude also supplied verification code. Claude and Gemini commented on the English throughout the manuscript. DeepSeek supplied language suggestions for the opening page. These AI checks do not constitute peer review. The manuscript has not undergone formal peer review. The Lean formalisation \cite{jury} covers pair-graph isomorphisms and edge counts only. It does not certify the colour maps or the probability results.
\nextpage
}
{\small\linespread{1.00}\selectfont

}

\end{document}